\documentclass[a4paper,reqno,10pt]{amsart}
\usepackage{a4wide,amssymb,tikz-cd}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfusetitle]{hyperref}
\hypersetup{pdftitle={A finite-dimensional counterexample to the telescope conjecture},
  pdfauthor={Haruhisa Enomoto}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{construction}[theorem]{Construction}
\newcommand{\D}{\mathsf{D}}
\newcommand{\percat}{\mathsf{per}}
\newcommand{\Loc}{\operatorname{Loc}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Kern}{\mathcal{K}}
\newcommand{\Lotimes}{\otimes^{\mathbf L}}

\title{A finite-dimensional counterexample to the telescope conjecture}
\author[H.\ Enomoto]{Haruhisa Enomoto}
\address{Parakeet Inc., Japan}
\email{haruhisa.enomoto.math@gmail.com}
\date{\today}

\begin{document}
\begin{abstract}
The telescope conjecture for the unbounded derived category of a ring asks
whether the kernel of every localization functor preserving coproducts is
generated, as a localizing subcategory, by perfect complexes. Over every
field, we construct a finite-dimensional algebra for which this conjecture
fails. Our algebra is connected and split basic of dimension eighteen,
with three simple modules and global dimension two, which is the least
possible global dimension for a counterexample.
\end{abstract}
\maketitle

\tableofcontents

\section{Introduction}

The telescope conjecture originated in stable homotopy theory.
Bousfield \cite[Conjecture~3.4]{Bousfield} asked whether every smashing
localization of spectra arises from a wedge of finite spectra, and
Ravenel \cite[Conjecture~1.33]{Ravenel} formulated this question for
smashing spectra. Ravenel's chromatic telescope
conjecture \cite[Conjecture~10.5]{Ravenel} was disproved by Burklund,
Hahn, Levy and Schlank \cite{BHLS} at every prime and every height at
least two. Keller \cite[Section~1]{Keller} formulated an algebraic
analogue, the generalized smashing conjecture, for compactly generated
triangulated categories. We refer the reader to Krause \cite{Krause00}
for an algebraic treatment of smashing subcategories in this setting.

In this paper, we consider the telescope conjecture for the unbounded
derived category $\D(R)$ of modules over a ring $R$. Recall that a
\emph{localization functor} on $\D(R)$ is an exact endofunctor $\ell$
with a natural transformation $\eta\colon 1\to\ell$ such that
$\ell\eta=\eta\ell$ is an isomorphism \cite[Section~2]{KS}. A
\emph{localizing subcategory} of $\D(R)$ is a full triangulated
subcategory closed under isomorphisms and arbitrary coproducts. It is
called \emph{smashing} if it is the kernel of a localization functor on
$\D(R)$ which preserves coproducts. The compact objects of $\D(R)$ are
precisely the perfect complexes, that is, the objects isomorphic to
bounded complexes of finitely generated projective modules. We denote by
$\percat R$ the subcategory of perfect complexes, and by
$\Loc(\mathcal X)$ the smallest localizing subcategory containing a class
of objects $\mathcal X$ of $\D(R)$. Every localizing subcategory
generated by perfect complexes is smashing \cite[p.~194]{Keller}. The
converse is the \emph{telescope conjecture} for $\D(R)$, which asks
whether every smashing subcategory $\mathcal S$ of $\D(R)$ satisfies
\[
                 \mathcal S=\Loc(\mathcal S\cap\percat R).
\]

Several classes of rings are known to satisfy the telescope conjecture.
Neeman \cite[Corollary~3.4]{Neeman} proved it for all commutative
noetherian rings. Over a commutative noetherian base ring, the conjecture
also holds for Azumaya algebras by Antieau
\cite[Lemmas~3.2 and~4.2 and Corollary~5.2]{Ant} and for path algebras of
simply laced Dynkin quivers by Antieau and Stevenson
\cite[Corollary~5.10]{AS}. For a field $k$, Hrbek and Sabatini
\cite[Example~3.8]{HS} showed that it holds for the path algebras of
finite acyclic quivers over $k[\epsilon]/(\epsilon^2)$. Moreover, Krause
and \v{S}\v{t}ov\'{\i}\v{c}ek \cite[Theorem~7.1]{KS} proved the
conjecture for all right hereditary rings, that is, rings of right global
dimension at most one. By \cite[Remark~7.3]{KS}, it holds as well for
rings derived equivalent to hereditary rings, including tilted algebras.

On the other hand, the telescope conjecture fails in general. Homological
epimorphisms give a major source of smashing subcategories. A ring
homomorphism $R\to R'$ is called a \emph{homological epimorphism} in the
sense of Geigle and Lenzing \cite[Theorem~4.4 and Definition~4.5]{GL} if
the multiplication map $R'\Lotimes_R R'\to R'$ is a quasi-isomorphism.
For such a homomorphism, the kernel of derived extension of scalars
$-\Lotimes_R R'$ is smashing \cite[Theorem~14.5]{Krause}. Using this,
Keller \cite[Section~2]{Keller} constructed a counterexample to the
telescope conjecture, namely, a commutative non-noetherian valuation
domain $A$ whose maximal ideal $\mathfrak m$ is nonzero and idempotent.
The quotient $A\to A/\mathfrak m$ is a homological epimorphism
\cite[pp.~1234--1235]{Krause}, and its smashing kernel is
$\Loc(\mathfrak m)$, which contains no nonzero perfect complex
\cite[Lemma~7.4]{KS}.

Further counterexamples have been constructed among commutative
non-noetherian rings. Krause and \v{S}\v{t}ov\'{\i}\v{c}ek
\cite[Proposition~7.6 and Example~7.8]{KS} gave a countable valuation
domain of global dimension two for which the conjecture fails. More
generally, Bazzoni and \v{S}\v{t}ov\'{\i}\v{c}ek \cite[p.~390]{BS} showed
that the conjecture holds for a valuation domain precisely when it has no
nonzero idempotent prime ideal. Balchin and Tecklenburg
\cite[Corollary~3.12 and Proposition~4.2]{BalTe} constructed valuation
domains of every positive finite Krull dimension for which the conjecture
fails. In \cite[Proposition~5.1 and Remark~5.2]{BalTe}, they also
constructed a valuation domain $R$ whose maximal ideal is the union of an
infinite strictly ascending chain of prime ideals. For this $R$,
\v{S}\v{t}ov\'{\i}\v{c}ek and Tecklenburg \cite[Example~4.11]{ST} showed
that the residue fields generate $\D(R)$ as a localizing subcategory
although the telescope conjecture fails. Outside the class of valuation
domains, Chuang and Lazarev \cite[Example~6.11 and Remark~6.12]{CL20}
gave a counterexample for the group algebra of the Pr\"ufer $p$-group
over $\mathbb F_p$.

In contrast to these commutative non-noetherian examples, we show that
the telescope conjecture can fail even for a finite-dimensional algebra
over any field. In particular, the telescope conjecture does not hold in
general for noncommutative noetherian rings, even of finite global
dimension. Now we are ready to state our main result.

\begin{maintheorem}\label{thm:A}
Over every field $k$, the algebra $\Lambda$ of Construction~\ref{con:algebra}
is connected and split basic of dimension $18$, with three simple modules
and global dimension two. There exists a homological epimorphism
$f\colon\Lambda\to J=M_3(k[\tau,\tau^{-1}])$
with smashing kernel $\Kern=\ker(-\Lotimes_\Lambda J)$ in $\D(\Lambda)$
such that the cone of $f$ as a morphism of $\Lambda$-modules satisfies
\[
   \operatorname{cone}(f)\ \in\ \Kern\setminus\Loc(\Kern\cap\percat\Lambda).
\]
\end{maintheorem}

Thus $\Loc(\Kern\cap\percat\Lambda)\subsetneq\Kern$, which shows that the
telescope conjecture fails for $\D(\Lambda)$. Global dimension two is the
least possible for a counterexample by \cite[Theorem~7.1]{KS}.

Let us explain the idea of the proof. To obtain an idempotent ideal as in
Keller's example, we consider the finitely presented $k$-algebra
$\Gamma=k\langle X,T,T^{-1}\rangle/(TX-X^2T)$, generated by $X$ and an
invertible element $T$ subject to $TX=X^2T$.
Since $TX=X^2T$, we have $X=T^{-1}X^2T=(T^{-1}X)(XT)$, thus the two-sided
ideal $(X)$ satisfies $(X)^2=(X)$. Moreover, the elements $T^{-n}XT^n$
($n\geq 0$) are successive square roots of $X$ in $\Gamma$, and they all
map to zero in the quotient $\Gamma/(X)\simeq k[\tau,\tau^{-1}]$.
Wodzicki \cite[Example~4.7(3)]{Wodzicki} considered the augmentation
ideal of the union of the polynomial rings in these roots, and Keller
\cite[p.~195]{Keller} localized that union at this ideal to obtain his
valuation domain.

Following Neeman, Ranicki and Schofield \cite[Theorem~1.1]{NRS}, we
realize $M_3(\Gamma)$ as a universal localization
$j\colon\Lambda\to M_3(\Gamma)$ of a finite-dimensional bound quiver
algebra $\Lambda$ of global dimension two. Composing $j$ with the
homomorphism induced by $\Gamma\to\Gamma/(X)\simeq k[\tau,\tau^{-1}]$, we
obtain $f\colon\Lambda\to J$ as follows.
\[
 \begin{tikzcd}[column sep=3.6em]
 \Lambda \arrow[r,"j"] & M_3(\Gamma)
 \arrow[r,"{X\mapsto 0,\ T\mapsto\tau}"] & J.
 \end{tikzcd}
\]
Computing $J\Lotimes_\Lambda J$, we show that $f$ is a homological
epimorphism, thus $\Kern$ is smashing and contains
$\operatorname{cone}(f)$. Here $j$ is the universal localization at three
morphisms between indecomposable projective modules. In contrast to
Keller's example, $\Kern$ also contains nonzero perfect complexes, such
as the cones of these three morphisms.

To show that $\operatorname{cone}(f)\notin\Loc(\Kern\cap\percat\Lambda)$,
we embed $\Gamma$ into a division ring $\Delta$ and consider the module
$U=\Delta^3$ of column vectors, viewed as a left $\Lambda$-module via
$j$. For a bounded complex $P$ whose terms are finite direct sums of
indecomposable projective modules, the differentials are represented via
$j$ by matrices over $\Gamma$, and their ranks over $\Delta$ do not
increase under the homomorphism $\Gamma\to k[\tau,\tau^{-1}]\subset k(\tau)$.
Thus every $P\in\Kern\cap\percat\Lambda$ satisfies $P\Lotimes_\Lambda U=0$.
Since $\ker(-\Lotimes_\Lambda U)$ is a localizing subcategory of
$\D(\Lambda)$, it contains $\Loc(\Kern\cap\percat\Lambda)$. On the other
hand, $X$ acts invertibly on $U$ and maps to zero in $J$. Using this, we
show that $J\otimes_\Lambda U=0$, which implies that
$\operatorname{cone}(f)\Lotimes_\Lambda U\ne0$. Therefore,
$\operatorname{cone}(f)\notin\Loc(\Kern\cap\percat\Lambda)$. Moreover, by
using the same module $U$, we show that $f$ itself is not a universal
localization.

\smallskip\noindent\textbf{Organization.}
This paper is organized as follows.
In Section~\ref{sec:algebra}, we construct $\Lambda$, compute its
dimension and global dimension, and realize $M_3(\Gamma)$ as a universal
localization of $\Lambda$.
In Section~\ref{sec:smashing}, we prove that $f\colon\Lambda\to J$ is a
homological epimorphism, which implies that $\Kern$ is smashing and
contains $\operatorname{cone}(f)$.
In Section~\ref{sec:perfect}, we construct the division ring $\Delta$ and
the $(\Lambda,\Delta)$-bimodule $U=\Delta^3$, show that
$P\Lotimes_\Lambda U=0$ for every $P\in\Kern\cap\percat\Lambda$,
complete the proof of Theorem~\ref{thm:A}, and show that $f$ is not a
universal localization.

\smallskip\noindent\textbf{Conventions and notation.}
Throughout this paper, $k$ is a field. All modules are right modules
unless otherwise specified, and we regard a module as a complex
concentrated in degree zero. For a quiver $Q$, we compose paths from left
to right, that is, for arrows $a\colon i\to j$ and $b\colon j\to\ell$,
the product $ab$ denotes the path given by $a$ followed by $b$. For
$3\times 3$ matrices, we index rows and columns by $0,1,2$ and denote by
$E_{ij}$ ($0\leq i,j\leq 2$) the standard matrix units.

\subsection*{Use of AI}
The author directed the research. GPT-6.2 Astra developed the example and
its proof. Claude Fable~5.2 independently checked the proof, and Claude
Opus~5.5 investigated related work. GPT-6.2 Astra drafted and revised
the manuscript, Claude Opus~5.5 organized and carried out the exposition
reviews, and Gemini~4 Neon polished the exposition, using the author's
paper-writing skills (\url{https://github.com/haruhisa-enomoto/math-paper-skills}).
GPT-6.2 Astra carried out the citation audit and the mathematical audits
of the polished manuscript.

\section{The bound quiver algebra and its universal localization}\label{sec:algebra}

In this section, we construct the bound quiver algebra $\Lambda$, compute
its dimension and global dimension, describe its homomorphisms to
$3\times 3$ matrix rings, and realize $M_3(\Gamma)$ as a universal
localization of $\Lambda$. Neeman, Ranicki and Schofield
\cite[Theorem~1.1 and Proposition~1.2]{NRS} realize a matrix ring over a
finitely presented algebra by localizing a quiver algebra of global
dimension at most two. We use their construction with three vertices,
placing copies of $X$ and $T$ between successive vertices. One additional arrow represents $X^2$ so that $TX=X^2T$ can be imposed
by quadratic relations, and we obtain an inverse of $T$ by inverting the
morphism corresponding to the first copy of $T$.

\begin{construction}\label{con:algebra}
Let $\Lambda=kQ/I$, where $Q$ is the following quiver.
\[
\begin{tikzpicture}[>=stealth, thick]
  \node (a) at (0,0) {$0$};
  \node (b) at (3.2,0) {$1$};
  \node (c) at (6.4,0) {$2$};
  \draw[->] (a) to[bend left=44] node[midway,above] {$h_0$} (b);
  \draw[->] (a) to[bend left=14] node[midway,above] {$x_0$} (b);
  \draw[->] (a) to[bend right=14] node[midway,below] {$t_0$} (b);
  \draw[->] (a) to[bend right=44] node[midway,below] {$y_0$} (b);
  \draw[->] (b) to[bend left=40] node[midway,above] {$h_1$} (c);
  \draw[->] (b) -- node[midway,above] {$x_1$} (c);
  \draw[->] (b) to[bend right=40] node[midway,below] {$t_1$} (c);
\end{tikzpicture}
\]
We denote by $e_i$ the trivial path at vertex $i$. The ideal $I$ is
generated by
\begin{equation}\label{eq:relations}
 \begin{aligned}
 r_1 &= x_0h_1-h_0x_1, &\qquad r_2 &= t_0h_1-h_0t_1,\\
 r_3 &= y_0h_1-x_0x_1, & r_4 &= t_0x_1-y_0t_1.
 \end{aligned}
\end{equation}
\end{construction}

\smallskip\noindent\textbf{Global dimension.}
Let $P_i=e_i\Lambda$ be the indecomposable projective module at vertex
$i$, and denote by $S_i$ its simple top. Left multiplication by an arrow
$a\colon i\to j$ induces a homomorphism $P_j\to P_i$.

\begin{proposition}\label{prop:dimension}
The algebra $\Lambda$ is connected and split basic of dimension $18$.
The projective dimensions of $S_0,S_1,S_2$ are $2,1,0$, respectively,
and $\Lambda$ has global dimension two.
\end{proposition}
\begin{proof}
In $Q$, there are three trivial paths, seven arrows, twelve paths of
length two, and no paths of greater length. The four relations in
\eqref{eq:relations} involve pairwise disjoint pairs of paths of length
two, hence they are linearly independent. Thus
$\dim_k\Lambda=3+7+(12-4)=18$. Since the arrow ideal is nilpotent with
quotient $k^3$, it is the Jacobson radical of $\Lambda$. Thus the three
simple modules $S_0,S_1,S_2$ are one-dimensional over $k$, and in
particular $\Lambda$ is split basic. Since $Q$ is connected and all
relations in \eqref{eq:relations} have length two, $\Lambda$ is
connected.

We have $P_2=S_2$, hence $S_2$ has projective dimension $0$. Since the
three arrows $h_1,x_1,t_1$ from $1$ to $2$ form a $k$-basis of $\rad P_1$
and $P_2=S_2$ is one-dimensional, we have $\rad P_1\simeq P_2^3$. For
$P_0$, the homomorphism $(h_0,x_0,t_0,y_0)\colon P_1^4\to P_0$ has image
$\rad P_0$. At vertex $1$, the four generators $e_1$ of $P_1^4$ map to
the linearly independent arrows $h_0,x_0,t_0,y_0$ in $P_0e_1$. Thus the
kernel $K$ of $(h_0,x_0,t_0,y_0)$ satisfies $Ke_0=Ke_1=0$. At vertex $2$,
this homomorphism maps the $12$-dimensional space $P_1^4e_2$ onto the
$8$-dimensional space $e_0\Lambda e_2$. Thus $\dim_k Ke_2=4$, with basis
corresponding to \eqref{eq:relations}. Since $P_2=S_2$ is
one-dimensional, we have $K\simeq P_2^4$. Therefore, we obtain the
following exact sequences of $\Lambda$-modules.
\[
\begin{tikzcd}[column sep=1.6em]
 0 \arrow[r] & P_2^4 \arrow[r] & P_1^4
 \arrow[r,"{(h_0,\,x_0,\,t_0,\,y_0)}"] &[3.2em] P_0 \arrow[r] & S_0 \arrow[r] & 0\\
 & 0 \arrow[r] & P_2^3
 \arrow[r,"{(h_1,\,x_1,\,t_1)}"] & P_1 \arrow[r] & S_1 \arrow[r] & 0.
\end{tikzcd}
\]
Both sequences are minimal projective resolutions since the maps between
projective modules have images contained in the radicals. Thus
$S_0,S_1,S_2$ have projective dimensions $2,1,0$, respectively. Since the
global dimension of a finite-dimensional algebra is the maximum of the
projective dimensions of its simple modules, $\Lambda$ has global
dimension two.
\end{proof}

\smallskip\noindent\textbf{Homomorphisms to matrix rings.}
Let $A$ be a $k$-algebra, and consider a $k$-algebra homomorphism
$kQ\to M_3(A)$ which sends $e_i$ to $E_{ii}$ and $h_i$ to $E_{i,i+1}$.
Since an arrow $a\colon i\to j$ belongs to $e_i(kQ)e_j$, its image is
$c_a E_{ij}$ for a unique $c_a\in A$. The images of $r_1,r_2,r_3$ are
zero if and only if the following three equalities hold.
\[
 c_{x_0}=c_{x_1},\qquad c_{t_0}=c_{t_1},\qquad c_{y_0}=c_{x_0}c_{x_1}.
\]
Suppose that $r_1,r_2,r_3$ map to zero, and put $X=c_{x_0}$ and
$T=c_{t_0}$. Then the images of the vertices and arrows are given by the
following table.
\[
 \begin{array}{c|ccccc}
        & e_i & h_i & x_i & t_i & y_0\\ \hline
 \text{image} & E_{ii} & E_{i,i+1} & XE_{i,i+1}
              & TE_{i,i+1} & X^2E_{01}.
 \end{array}
\]
For any $X,T\in A$, this assignment induces a $k$-algebra homomorphism
$\Lambda\to M_3(A)$ if and only if $r_4$ maps to zero, that is, if and
only if
\begin{equation}\label{eq:scalar}
                         TX=X^2T.
\end{equation}

\smallskip\noindent\textbf{Universal localization.}
Let $\Gamma=k\langle X,T,T^{-1}\rangle/(TX-X^2T)$ be the $k$-algebra
generated by $X$ and an invertible element $T$ subject to
\eqref{eq:scalar}. Taking $X,T\in\Gamma$ in the table above, we obtain a
$k$-algebra homomorphism $j\colon\Lambda\to M_3(\Gamma)$. We show that
$j$ is a universal localization of $\Lambda$.

\begin{proposition}\label{prop:universal}
The homomorphism $j\colon\Lambda\to M_3(\Gamma)$ is universal among ring
homomorphisms $\Lambda\to S$ that invert the homomorphisms
\[
 h_0,t_0\colon P_1\longrightarrow P_0,\qquad h_1\colon P_2\longrightarrow P_1
\]
after applying $-\otimes_\Lambda S$.
\end{proposition}
\begin{proof}
First, we show that $j$ itself inverts $h_0,t_0,h_1$ after applying
$-\otimes_\Lambda M_3(\Gamma)$. Under the identification
$P_i\otimes_\Lambda M_3(\Gamma)\simeq E_{ii}M_3(\Gamma)$, the induced
maps for $h_0,t_0,h_1$ are left multiplication by $E_{01}, TE_{01}, E_{12}$,
with inverses given by left multiplication by $E_{10}, T^{-1}E_{10}, E_{21}$,
respectively. Thus $j$ inverts $h_0,t_0,h_1$.

Next, let $\varphi\colon\Lambda\to S$ be a ring homomorphism inverting
$h_0,t_0,h_1$ after applying $-\otimes_\Lambda S$, and put
$p_i=\varphi(e_i)$ for $i=0,1,2$. Since $P_i\otimes_\Lambda S\simeq p_iS$,
left multiplication by $\varphi(h_0)$ and $\varphi(h_0h_1)$ induces
isomorphisms $p_1S\xrightarrow{\sim}p_0S$ and
$p_2S\xrightarrow{\sim}p_0S$ of right $S$-modules. Using these
isomorphisms on the decomposition $S_S=p_0S\oplus p_1S\oplus p_2S$, we
obtain a ring isomorphism
$S\simeq\operatorname{End}_S(S_S)\simeq M_3(p_0Sp_0)$ which sends $p_i$
to $E_{ii}$ and $\varphi(h_i)$ to $E_{i,i+1}$. For every $\lambda\in k$,
the element $\lambda\cdot 1_\Lambda$ commutes with $e_i$ and $h_i$, thus
$\varphi(\lambda\cdot 1_\Lambda)$ corresponds to the diagonal matrix
$\varphi(\lambda e_0)I_3$ in $M_3(p_0Sp_0)$. By the same calculation as
in the table above, the images of $x_0,x_1,t_0,t_1,y_0$ in $M_3(p_0Sp_0)$
are given by two elements $X',T'\in p_0Sp_0$ satisfying
$T'X'=(X')^2T'$. Since $\lambda\cdot 1_\Lambda$ commutes with $x_0$ and
$t_0$ in $\Lambda$, both $X'$ and $T'$ commute with $\varphi(\lambda e_0)$
for every $\lambda\in k$. Moreover, $T'$ is invertible in $p_0Sp_0$ since
$t_0$ induces an isomorphism $p_1S\xrightarrow{\sim}p_0S$. Therefore, the
assignments $\lambda\mapsto\varphi(\lambda e_0)$, $X\mapsto X'$, and
$T\mapsto T'$ define a ring homomorphism $\Gamma\to p_0Sp_0$. Applying
$M_3(-)$ and composing with $M_3(p_0Sp_0)\simeq S$, we obtain a ring
homomorphism $\psi\colon M_3(\Gamma)\to S$ satisfying
$\psi\circ j=\varphi$.

Finally, we show the uniqueness of $\psi$. For any ring homomorphism
$\psi\colon M_3(\Gamma)\to S$ with $\psi\circ j=\varphi$, we have
$\psi(E_{ii})=p_i$ and $\psi(E_{i,i+1})=\varphi(h_i)$. Since
$E_{i,i+1}E_{i+1,i}=E_{ii}$ and $E_{i+1,i}E_{i,i+1}=E_{i+1,i+1}$, the
element $\psi(E_{i+1,i})\in p_{i+1}Sp_i$ is uniquely determined as the
inverse of the isomorphism $\varphi(h_i)\colon p_{i+1}S\xrightarrow{\sim}p_iS$.
Hence $\psi$ is uniquely determined on all matrix units $E_{ij}$. It is
then uniquely determined on the generators of $\Gamma$ in the $(0,0)$
corner by $\psi(\lambda E_{00})=\varphi(\lambda e_0)$,
$\psi(XE_{00})=\varphi(x_0)\psi(E_{10})$, and
$\psi(TE_{00})=\varphi(t_0)\psi(E_{10})$ (together with its inverse in
$p_0Sp_0$). Thus $\psi$ is unique.
\end{proof}

\section{A smashing localization}\label{sec:smashing}

In this section, we define the homomorphism $f\colon\Lambda\to J$ from
the universal localization $j\colon\Lambda\to M_3(\Gamma)$ of
Section~\ref{sec:algebra}, and we show that $f$ is a homological
epimorphism. Put $L=k[\tau,\tau^{-1}]$ and $J=M_3(L)$. The quotient
$\Gamma\to\Gamma/(X)\simeq L$, sending $X$ to $0$ and $T$ to $\tau$,
induces a $k$-algebra homomorphism $M_3(\Gamma)\to J$. Composing $j$
with this homomorphism, we obtain $f\colon\Lambda\to J$. Taking
$(X,T)=(0,\tau)$ in the table of Section~\ref{sec:algebra}, we have
\begin{equation}\label{eq:f}
 f(e_i)=E_{ii},\qquad f(h_i)=E_{i,i+1},\qquad
 f(t_i)=\tau E_{i,i+1},\qquad f(x_i)=f(y_0)=0.
\end{equation}
We compute $J\Lotimes_\Lambda J$ to show that the kernel of
$-\Lotimes_\Lambda J$ is smashing.

\begin{proposition}\label{prop:mult}
The multiplication map $\mu\colon J\Lotimes_\Lambda J\to J$ is an
isomorphism in $\D(J)$. In particular, $f$ is a homological epimorphism.
\end{proposition}
\begin{proof}
The first terms of the bimodule resolution of a bound quiver algebra are
indexed by vertices, arrows and minimal relations, and the differential
on a relation is induced by the universal derivation
\cite[pp.~324--325]{BK}. We divide the proof into two steps. First, we
derive these terms and maps from the relative bar resolution and pass to
the $(0,0)$ corner after tensoring with $J$ on both sides. Next, we prove
exactness of the resulting complex.

\smallskip\noindent\textbf{Step 1. A complex on the vertices, arrows and relations.}
Put
\[
 W=L\otimes_k L=k[u^{\pm1},v^{\pm1}],\qquad
 u=\tau\otimes1,\quad v=1\otimes \tau.
\]
For any $J$-bimodule $N$, multiplication by matrix units induces
isomorphisms $E_{ii}NE_{jj}\simeq E_{00}NE_{00}$ for all $i,j$. Thus it
suffices to show that the $(0,0)$ corner of $\mu$ is a quasi-isomorphism.
Its source has homology $E_{00}\operatorname{Tor}^\Lambda_n(J,J)E_{00}$
in degree $n$, and its codomain is $E_{00}JE_{00}\simeq L$ in degree zero.

We denote by $\Lambda_j$ the degree-$j$ part of $\Lambda$ for the
grading by path length. Then $\Lambda_0=ke_0\oplus ke_1\oplus ke_2$, and
$\Lambda_+=\Lambda_1\oplus\Lambda_2$ is the radical. Consider the
normalized bar resolution of $\Lambda$ relative to $\Lambda_0$. Its term
in degree $n$ is
$\Lambda\otimes_{\Lambda_0}\Lambda_+^{\otimes_{\Lambda_0} n}\otimes_{\Lambda_0}\Lambda$,
with $\Lambda_+^{\otimes_{\Lambda_0}0}=\Lambda_0$. These are projective
$\Lambda$-bimodules since $\Lambda_0\otimes_k\Lambda_0$ is a product of
fields. Since each term and the augmentation term $\Lambda$ are
projective as left $\Lambda$-modules, the augmented resolution splits as
a complex of left $\Lambda$-modules. Thus applying $J\otimes_\Lambda-$
preserves exactness. Since $\Lambda_0\simeq k^3$ is semisimple, each
term $J\otimes_{\Lambda_0}\Lambda_+^{\otimes_{\Lambda_0} n}\otimes_{\Lambda_0}\Lambda$
of the resulting complex is a projective $\Lambda$-module. Thus we
obtain a projective resolution of $J$ as a $\Lambda$-module.
Tensoring on the right with $J$ and taking the $(0,0)$ corner, we obtain
the complex with terms
\[
 E_{00}J\otimes_{\Lambda_0} \Lambda_+^{\otimes_{\Lambda_0} n}\otimes_{\Lambda_0} JE_{00}.
\]
Since $E_{00}Je_i=LE_{0i}$ and $e_jJE_{00}=LE_{j0}$, each basis element
of $e_i\Lambda_+^{\otimes_{\Lambda_0} n}e_j$ contributes a free
$W$-summand generated by $E_{0i}$ on the left and $E_{j0}$ on the right.
In degree zero, there are three vertex generators
$p_i=E_{0i}\otimes e_i\otimes E_{i0}$ for $0\leq i\leq2$. In degree one,
there are seven arrows and eight basis elements of $\Lambda_2$. Since $Q$
has no paths of length greater than two, we have
$\Lambda_+\otimes_{\Lambda_0}\Lambda_+=\Lambda_1\otimes_{\Lambda_0}\Lambda_1$,
thus the twelve composable pairs of arrows form a $W$-basis in degree two,
and all terms of degree $n\geq3$ are zero.

For a path $q$ of positive length from $i$ to $j$, we write
$f(q)=c_q(\tau)E_{ij}$ and put $[q]=E_{0i}\otimes q\otimes E_{j0}$ in
degree one, extending linearly to elements of $e_i\Lambda_+e_j$. For an
arrow $a$, the polynomial $c_a(\tau)$ is given by \eqref{eq:f}. For
arrows $a\colon i\to j$ and $b\colon j\to\ell$, we put
$[a|b]=E_{0i}\otimes a\otimes b\otimes E_{\ell0}$. For any linear
combination $r=\sum_{a,b}\lambda_{ab}ab$ of paths of length two in $kQ$,
we put $\widehat r=\sum_{a,b}\lambda_{ab}[a|b]$ in degree two. In the
corner complex, the bar differentials are
\begin{equation}\label{eq:faces}
 \partial_1[q]=c_q(u)p_j-c_q(v)p_i,\qquad
 \partial_2[a|b]=c_a(u)[b]-[ab]+c_b(v)[a],
\end{equation}
where $u$ acts on the left tensor factor and $v$ on the right.

In the $k$-span of the twelve elements $[a|b]$, path multiplication
$[a|b]\mapsto ab\in\Lambda_2$ has kernel with basis
$\widehat r_1,\ldots,\widehat r_4$ by \eqref{eq:relations}. Take a
$k$-linear complement $H$ to this kernel and put $H_W=W\otimes_k H$.
Identifying the term in degree one with
$(W\otimes_k\Lambda_1)\oplus(W\otimes_k\Lambda_2)$ via
$w\otimes q\mapsto w[q]$, we obtain the following commutative diagram.
\[
\begin{tikzcd}[column sep=3em,row sep=1.6em]
 H_W \arrow[r,"\partial_2"] \arrow[dr,"\sim"'] &
 (W\otimes_k\Lambda_1)\oplus(W\otimes_k\Lambda_2)
 \arrow[d,"\mathrm{pr}_2"]\\
 & W\otimes_k\Lambda_2.
\end{tikzcd}
\]
By \eqref{eq:faces}, the composite is minus path multiplication, which
is an isomorphism onto the free $W$-module $W\otimes_k\Lambda_2$ of rank
eight. Thus $H_W\to\partial_2(H_W)$ is a contractible subcomplex, and
projection to the quotient is a quasi-isomorphism. In degree one,
subtracting a unique element of $\partial_2(H_W)$ cancels the
$W\otimes_k\Lambda_2$ component, hence the seven arrow classes $[a]$
form a $W$-basis of the quotient. In degree two, the four classes
$\widehat r_1,\ldots,\widehat r_4$ form a $W$-basis of the quotient by
$H_W$. We denote these quotient classes by the same symbols. With
$d_2,d_1$ induced by $\partial_2,\partial_1$, the augmented quotient
complex is
\begin{equation}\label{eq:corner}
 \begin{tikzcd}[column sep=2.8em]
 W^4 \arrow[r,"d_2"] & W^7 \arrow[r,"d_1"] & W^3
 \arrow[r,"\pi"] & L.
 \end{tikzcd}
\end{equation}
Here $\pi$ is induced by multiplication. Since $E_{0i}E_{i0}=E_{00}$, we
have $\pi(p_i)=1$ in $E_{00}JE_{00}\simeq L$, where $u$ and $v$ act as
$\tau$.

\smallskip\noindent\textbf{Step 2. Exactness of \eqref{eq:corner}.}
By \eqref{eq:f} and \eqref{eq:faces}, we have
\[
 d_1[h_i]=p_{i+1}-p_i,\qquad d_1[t_i]=u p_{i+1}-v p_i,\qquad
 d_1[x_i]=d_1[y_0]=0.
\]
For each $\widehat r_i$, the $W\otimes_k\Lambda_2$ component of
$\partial_2(\widehat r_i)$ in \eqref{eq:faces} is zero since $r_i=0$ in
$\Lambda_2$. By \eqref{eq:faces}, the remaining arrow terms give
\begin{align*}
 d_2(\widehat r_1)&=[x_0]-[x_1],&
 d_2(\widehat r_2)&=[t_0]-[t_1]+u[h_1]-v[h_0],\\
 d_2(\widehat r_3)&=[y_0],&
 d_2(\widehat r_4)&=u[x_1]-v[y_0].
\end{align*}
Since $d_2(\widehat r_3)=[y_0]$, $d_2(\widehat r_4)=u[x_1]-v[y_0]$,
$d_2(\widehat r_1)=[x_0]-[x_1]$, and $u$ is a unit in $W$, the images of
$\widehat r_1,\widehat r_3,\widehat r_4$ form a $W$-basis of
$W[x_0]\oplus W[x_1]\oplus W[y_0]$. Moreover, the coefficient of $[t_1]$
in $d_2(\widehat r_2)$ is $-1$, and $[t_1]$ does not appear in
$d_2(\widehat r_1),d_2(\widehat r_3),d_2(\widehat r_4)$. Thus $d_2$ is
split injective, and its image has complement
$W[h_0]\oplus W[h_1]\oplus W[t_0]$ in $W^7$.

The restriction of $d_1$ to $W[h_0]\oplus W[h_1]$ is an isomorphism onto
$W(p_1-p_0)\oplus W(p_2-p_1)$. A complementary generator in
$W[h_0]\oplus W[h_1]\oplus W[t_0]$ is $[t_0]-u[h_0]$, whose image under
$d_1$ is $(u-v)p_0$. In $W^3$, we have
$W^3=W(p_1-p_0)\oplus W(p_2-p_1)\oplus Wp_0$, with
$\pi(p_1-p_0)=\pi(p_2-p_1)=0$ and $\pi(p_0)=1$. Since $d_1\circ d_2=0$,
splitting off the two isomorphisms $W^4\xrightarrow{\sim}\operatorname{im} d_2$
and $W[h_0]\oplus W[h_1]\xrightarrow{\sim}W(p_1-p_0)\oplus W(p_2-p_1)$
from \eqref{eq:corner}, we obtain the sequence
\[
 \begin{tikzcd}
 0\arrow[r] & W\arrow[r,"u-v"] & W\arrow[r,"{u,v\,\mapsto\,\tau}"]
 & L\arrow[r] & 0.
 \end{tikzcd}
\]
Since $W$ is an integral domain and $W/(u-v)\simeq L$, this sequence is
exact. Thus \eqref{eq:corner} is exact, and the $(0,0)$ corner of $\mu$
is a quasi-isomorphism.
\end{proof}

\begin{corollary}\label{cor:smashing}
The kernel $\Kern$ of $-\Lotimes_\Lambda J$ is smashing, and the cone
of $f$ belongs to $\Kern$.
\end{corollary}
\begin{proof}
Consider the adjunction given by extension and restriction of scalars.
\[
\begin{tikzcd}[column sep=4.5em]
 \D(\Lambda)\arrow[r,shift left=1.4ex,"F\,=\,-\Lotimes_\Lambda J"]
 & \D(J)\arrow[l,shift left=1.4ex,"G" ]
\end{tikzcd}
\]
Since $f$ is a homological epimorphism by Proposition~\ref{prop:mult},
$G$ is fully faithful and $GF$ is a localization functor preserving
coproducts \cite[Theorem~14.5]{Krause}. Thus $\Kern=\ker F=\ker(GF)$ is
smashing. Put $C=\operatorname{cone}(f)$ in $\D(\Lambda)$. Applying
$-\Lotimes_\Lambda J$ to its defining triangle, we obtain the triangle
in the first row of the following commutative diagram.
\[
 \begin{tikzcd}[column sep=2.1em,row sep=1.6em]
 J\arrow[r,"{f\,\Lotimes\,J}"]\arrow[dr,equal] &
 J\Lotimes_\Lambda J\arrow[d,"\mu","\sim"']\arrow[r] &
 C\Lotimes_\Lambda J\arrow[r] & J[1]\\
 & J.
 \end{tikzcd}
\]
Since $\mu$ is an isomorphism and $\mu\circ(f\Lotimes_\Lambda J)=\mathrm{id}_J$,
the morphism $f\Lotimes_\Lambda J$ is an isomorphism, thus
$C\Lotimes_\Lambda J=0$.
\end{proof}

In fact, $\Kern=\Loc(\operatorname{cone}(f))$ holds. For a homological
epimorphism of algebras over a field, Nicol\'as and Saor\'in
\cite[pp.~1231--1232]{NS} show that the fibre of the localization unit
on the regular module generates the kernel. Here that unit is $f$, and
its fibre is $\operatorname{cone}(f)[-1]$.

Note that $\Kern$ also contains nonzero perfect complexes. For example,
$h_0,h_1,t_0$ are morphisms between nonisomorphic indecomposable
projective modules, thus their cones are nonzero, and all three maps
become isomorphisms after applying $-\otimes_\Lambda J$. Moreover, there
exist perfect complexes $P\in\Kern$ such that
$P\Lotimes_\Lambda M_3(\Gamma)\ne0$. For example,
$h_0-x_0\colon P_1\to P_0$ becomes an isomorphism over $J$, thus its
cone belongs to $\Kern$. On the other hand, under
$-\otimes_\Lambda M_3(\Gamma)$, the map $h_0-x_0$ is given by left
multiplication by $(1-X)E_{01}$. Since $1-X$ maps to $0$ under the
algebra homomorphism $\Gamma\to k$ sending $X$ and $T$ to $1$, the
element $1-X$ is not invertible in $\Gamma$. Thus
$\operatorname{cone}(h_0-x_0)\Lotimes_\Lambda M_3(\Gamma)\ne0$.

\section{Perfect complexes in the smashing kernel}\label{sec:perfect}

By Corollary~\ref{cor:smashing}, $\Kern$ is smashing and contains
$\operatorname{cone}(f)$. In this section, we show that
$\operatorname{cone}(f)\notin\Loc(\Kern\cap\percat\Lambda)$, and then
complete the proof of Theorem~\ref{thm:A}. To embed $\Gamma$ into a
division ring $\Delta$, we realize $X$ as an indeterminate $z$ in
\eqref{eq:scalar} and represent the endomorphism $z\mapsto z^2$ by
conjugation with an invertible element $s$. For this, we first adjoin
successive square roots of $z$ to $k(z)$ so that $z\mapsto z^2$ becomes
an automorphism.

\begin{construction}\label{con:skew}
Let $\Omega$ be the union of rational function fields given by the
inclusions
\[
\begin{tikzcd}[column sep=3.2em]
 k(z_0)\arrow[r,hook,"{z_0\mapsto z_1^2}"] &
 k(z_1)\arrow[r,hook,"{z_1\mapsto z_2^2}"] &
 k(z_2)\arrow[r,hook] & \cdots.
\end{tikzcd}
\]
Put $z=z_0$. The substitutions $\sigma(z_n)=z_n^2$ define a
$k$-automorphism of $\Omega$ with inverse $z_n\mapsto z_{n+1}$. Let
$\Omega[s,s^{-1};\sigma]$ be the skew Laurent polynomial ring with
$sc=\sigma(c)s$ for $c\in\Omega$. Since $\sigma$ is an automorphism,
nonzero skew polynomials in $\Omega[s;\sigma]$ have common multiples on
both sides \cite[Theorem~6, p.~484, and pp.~486--487]{Ore}. Thus
$\Omega[s;\sigma]$ admits a division ring of right fractions, which we
denote by $\Delta$. Since $s$ is invertible in $\Delta$, the ring
$\Delta$ is also the division ring of right fractions of
$\Omega[s,s^{-1};\sigma]$.
\end{construction}

\smallskip\noindent\textbf{Reduction at zero.}
Put $R_0=\bigcup_{n\geq0}k[z_n]$. The assignments $X\mapsto z$ and
$T\mapsto s$ define a $k$-algebra isomorphism
$\Gamma\xrightarrow{\sim}R_0[s,s^{-1};\sigma]$. Indeed, the relation
$TX=X^2T$ in $\Gamma$ gives
\[
 (T^{-(n+1)}XT^{n+1})^2=T^{-n}(T^{-1}X^2T)T^n=T^{-n}XT^n
\]
and $T(T^{-n}XT^n)=(T^{-n}XT^n)^2T$ for all $n\geq0$. Thus the
assignments $z_n\mapsto T^{-n}XT^n$ agree on the inclusions
$k[z_n]\subset k[z_{n+1}]$, and together with $s\mapsto T$ they define
the inverse homomorphism. This is an instance of the isomorphism of skew
Laurent rings constructed by Jordan
\cite[Section~2 and Example~5.9]{Jordan} for $R=k[z]$ and
$\alpha(z)=z^2$, with $R_0$ as his overring $A(R,\alpha)$. Matczuk
\cite{Matczuk} also uses this algebra $R_0$ with its squaring
automorphism and the skew polynomial ring $\Omega[s;\sigma]$ over its
fraction field in his examples of Cohn--Jordan extensions.

To reduce rational coefficients at zero, we pass to a valuation ring
$V\subset\Omega$ (as in \cite[p.~195]{Keller}) as follows. For
$c\in k(z_n)^\times$, put $\nu(c)=2^{-n}\operatorname{ord}_{z_n=0}(c)$.
Substitution of $z_{n+1}^2$ for $z_n$ doubles the order at zero. Thus
$\nu(c)$ is independent of $n$, and the valuations on the fields
$k(z_n)$ define a valuation $\nu$ on $\Omega$. At each stage, an element
of $k(z_n)$ has nonnegative valuation if and only if it belongs to the
localization $k[z_n]_{(z_n)}$. Thus the valuation ring is
$V=\bigcup_{n\geq0}k[z_n]_{(z_n)}=(R_0)_{(z_0,z_1,\ldots)}$, with
residue field $k$ given by evaluation at zero.

Since $\nu(\sigma(c))=2\nu(c)$, both $\sigma$ and $\sigma^{-1}$ preserve
$V$ and its maximal ideal. The induced automorphism on the residue field
$k$ is the identity. Put $B=V[s,s^{-1};\sigma]$. Applying the residue
map $V\to k$ to the coefficients defines a ring homomorphism
$\rho\colon B\to L$ with $\rho(s)=\tau$.

The inclusion $\Gamma\simeq R_0[s,s^{-1};\sigma]\subset B$ sends $X$ to
$z$ and $T$ to $s$. Composing $j$ with the induced homomorphism
$M_3(\Gamma)\to M_3(B)$, we obtain a $k$-algebra homomorphism
$\widetilde g\colon\Lambda\to M_3(B)$. Let
$g\colon\Lambda\to M_3(\Delta)$ be its composite with the inclusion
$M_3(B)\hookrightarrow M_3(\Delta)$. Since $\rho(z)=0$ and
$\rho(s)=\tau$, we have the following commutative diagram, where
$M_3(\rho)$ applies $\rho$ entrywise.
\begin{equation}\label{eq:reduction}
 \begin{tikzcd}[column sep=3em,row sep=2.3em]
 & M_3(B)\arrow[dr,hook]\arrow[d,"M_3(\rho)"] &\\
 \Lambda \arrow[ur,"\widetilde g"]\arrow[r,"f"']\arrow[rr,bend right=25,"g"']
 & M_3(L) & M_3(\Delta).
 \end{tikzcd}
\end{equation}
Let $U=\Delta^3$ be the $(\Lambda,\Delta)$-bimodule of column vectors,
with left $\Lambda$-action via $g$ and right $\Delta$-action by scalar
multiplication. In particular, $e_iU$ has right dimension one over
$\Delta$ for each $i=0,1,2$.

To transfer acyclicity of a perfect complex from $J$ to $U$, we compare
matrix ranks before and after applying $\rho$. For a matrix over $\Delta$,
its rank is the dimension of the right $\Delta$-span of its columns. We
denote by $k(\tau)$ the fraction field of $L$. For a rectangular matrix
$D$ over $B$, we denote by $\rho(D)$ the matrix over $L$ obtained by
applying $\rho$ entrywise.

\begin{lemma}\label{lem:rank}
For every rectangular matrix $D$ over $B$, we have
$\rank_\Delta D\geq \rank_{k(\tau)}\rho(D)$.
\end{lemma}
\begin{proof}
Take $\rank_{k(\tau)}\rho(D)$ columns of $D$ whose images under $\rho$
are linearly independent over $k(\tau)$, and let $D'$ be the submatrix
on those columns. Suppose that $D'w=0$ for some nonzero column vector
$w$ over $\Delta$. Since $\Delta$ is the division ring of right
fractions of $\Omega[s,s^{-1};\sigma]$, we may multiply $w$ on the right
by a common denominator and assume that all entries of $w$ belong to
$\Omega[s,s^{-1};\sigma]$. Write each entry as $\sum_j s^j c_j$ with
coefficients $c_j\in\Omega$ on the right. Take a nonzero coefficient $c$
of least valuation among all entries of $w$. Then every right
coefficient of $wc^{-1}$ belongs to $V$ and at least one of them is $1$.
In particular, all entries of $wc^{-1}$ belong to $B$. Since the powers
of $\tau$ form a $k$-basis of $L$ and at least one coefficient of
$wc^{-1}$ maps to $1\in k$, we have $\rho(wc^{-1})\ne0$. On the other
hand, $\rho(D')\rho(wc^{-1})=\rho(D'wc^{-1})=0$, which is a
contradiction. Thus the columns of $D'$ are linearly independent over
$\Delta$, which implies that $\rank_\Delta D\geq\rank_{k(\tau)}\rho(D)$.
\end{proof}

We remark that Lemma~\ref{lem:rank} can also be deduced from the
localization of Brungs and T\"orner
\cite[Section~2, Lemma~3 and Theorem~1]{BT}. Indeed, $\sigma$ and
$\sigma^{-1}$ preserve $V$ and its maximal ideal. Taking the zero skew
derivation in \cite{BT}, we see that the left denominator set in
$V[s;\sigma]$ consists of the polynomials having a unit coefficient,
that is, those with nonzero image under $\rho$. The resulting
localization lies in $\Delta$ and contains $B$, since $s$ belongs to the
denominator set. Moreover, $\rho$ extends to a surjection from this
localization onto $k(\tau)$, and every fraction with nonzero image is a
unit since its numerator also belongs to the denominator set. Thus we
obtain a specialization from $\Delta$ to $k(\tau)$ over $B$ in the sense
of Cohn \cite[Section~4.1]{Cohn}. Both $\Delta$ and $k(\tau)$ are
generated as division rings by the respective images of $B$. By
\cite[Theorem~4.4.1]{Cohn}, every square submatrix over $B$ invertible
after applying $\rho$ is invertible over $\Delta$, which implies
Lemma~\ref{lem:rank}. For the equivalent formulation in terms of
Sylvester matrix rank functions, we refer the reader to Jaikin-Zapirain
\cite[p.~7]{Jaikin}.

\begin{proposition}\label{prop:perfect}
If $P$ is a perfect complex in $\Kern$, then $P\Lotimes_\Lambda U=0$.
\end{proposition}
\begin{proof}
We may assume that $P$ is a bounded complex whose terms are finite
direct sums of the indecomposable projective modules $P_i$. We regard $L^3\simeq JE_{00}$ as a left $\Lambda$-module via $f$. Then
$L^3$ is a direct summand of $J$ as a left $\Lambda$-module. For each $i$, we
have $P_i\otimes_\Lambda L^3\simeq L$ and
$P_i\otimes_\Lambda U\simeq e_iU\simeq\Delta$. A homomorphism
$P_j\to P_i$ of $\Lambda$-modules is given by left multiplication by an
element $a\in e_i\Lambda e_j$, and we have $\widetilde g(a)=bE_{ij}$ for
a unique element $b\in B$. Thus each differential $P^n\to P^{n+1}$ is
represented by a matrix $D^n$ over $B$. By \eqref{eq:reduction}, the
images of $D^n$ over $\Delta$ and $L$ are the differentials of
$P\otimes_\Lambda U$ and $P\otimes_\Lambda L^3$, respectively.

Since $P\in\Kern$, the complex $P\otimes_\Lambda J$ is acyclic. Since
$L^3$ is a direct summand of $J$ as a left $\Lambda$-module,
$P\otimes_\Lambda L^3$ is a direct summand of $P\otimes_\Lambda J$,
hence is acyclic. Tensoring over $L$ with $k(\tau)$ preserves acyclicity
since $k(\tau)$ is a flat $L$-module. Let $m_n$ be the number of
indecomposable projective summands of $P^n$, counted with multiplicity.
Since $(P\otimes_\Lambda L^3)\otimes_L k(\tau)$ is acyclic and has
dimension $m_n$ in degree $n$, the dimension formula for homology over a
division ring (see Chuang and Lazarev \cite[Proposition~3.9, (3.1)]{CL}
for its generalization to ranks on perfect complexes) and
Lemma~\ref{lem:rank} imply that
\[
 m_n=\rank_{k(\tau)}\rho(D^{n-1})+\rank_{k(\tau)}\rho(D^n)
 \ \leq\ \rank_\Delta D^{n-1}+\rank_\Delta D^n
 \ \leq\ m_n.
\]
Here the last inequality follows from
$\operatorname{im}D^{n-1}\subseteq\ker D^n$ over $\Delta$, since
$\dim_\Delta\ker D^n=m_n-\rank_\Delta D^n$. Thus
$\operatorname{im}D^{n-1}=\ker D^n$ for every $n$, hence
$P\otimes_\Lambda U$ is acyclic. Since $P$ is a bounded complex of
projective modules, we have $P\Lotimes_\Lambda U=0$.
\end{proof}

Now we are ready to prove Theorem~\ref{thm:A}.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Propositions~\ref{prop:dimension} and~\ref{prop:mult} and
Corollary~\ref{cor:smashing}, it remains to show that
$C=\operatorname{cone}(f)$ does not belong to
$\Loc(\Kern\cap\percat\Lambda)$.

First, we show that $J\otimes_\Lambda U=0$. Since $1=e_0+e_1+e_2$ and
$f(e_i)=E_{ii}$, the tensor product $J\otimes_\Lambda U$ is generated by
pure tensors $b\otimes w$ with $b\in JE_{ii}$ and $w\in e_iU$ for
$i=0,1,2$. On $U$, the arrow $x_0$ acts by left multiplication by
$g(x_0)=zE_{01}$. Since $z$ is invertible in $\Delta$, this maps $e_1U$
onto $e_0U$. For any $b\in JE_{00}$ and $w\in e_1U$, we have
$b\otimes x_0w=bf(x_0)\otimes w=0$ since $f(x_0)=0$. Thus every such pure
tensor is zero for $i=0$. For $i=0,1$, right multiplication by
$f(h_i)=E_{i,i+1}$ maps $JE_{ii}$ onto $JE_{i+1,i+1}$. Thus every pure
tensor for $i+1$ has the form $bf(h_i)\otimes w=b\otimes h_iw$ with
$b\in JE_{ii}$ and $h_iw\in e_iU$. By induction on $i$, every such pure
tensor is zero for $i=0,1,2$, thus $J\otimes_\Lambda U=0$.

Next, we apply $-\Lotimes_\Lambda U$ to the triangle
$\Lambda\to J\to C\to\Lambda[1]$. Using
$H^0(J\Lotimes_\Lambda U)\simeq J\otimes_\Lambda U$, we obtain the
following exact sequence in cohomology.
\[
 \begin{tikzcd}
 H^{-1}(C\Lotimes_\Lambda U)\arrow[r] & U \arrow[r] &
 J\otimes_\Lambda U=0.
 \end{tikzcd}
\]
Since $U\ne0$, we have $C\Lotimes_\Lambda U\ne0$. The kernel of
$-\Lotimes_\Lambda U$ is a localizing subcategory of $\D(\Lambda)$ since
this functor is exact and preserves arbitrary coproducts. By
Proposition~\ref{prop:perfect}, it contains $\Kern\cap\percat\Lambda$,
thus it contains $\Loc(\Kern\cap\percat\Lambda)$. Therefore,
$C\notin\Loc(\Kern\cap\percat\Lambda)$.
\end{proof}

Note that $\Loc(\Kern\cap\percat\Lambda)\subsetneq\ker(-\Lotimes_\Lambda U)$
holds. Indeed, put $P=\operatorname{cone}(x_0\colon P_1\to P_0)$. Since
$g(x_0)=zE_{01}$ and $z$ is invertible in $\Delta$, we have
$P\Lotimes_\Lambda U=0$. On the other hand, $f(x_0)=0$ and
$E_{00}J\ne0$, thus $P\Lotimes_\Lambda J\ne0$ and $P\notin\Kern$.

Finally, we show that $f$ is not a universal localization. More
generally, Krause \cite[Definition~15.1]{Krause} considers ring
homomorphisms which are universal among those under which a prescribed
class of perfect complexes becomes acyclic. The homomorphism $f$ does
not have this universal property for any class of perfect complexes.
Indeed, as a left $\Lambda$-module, $M_3(\Delta)$ is the direct sum of
three copies of $U$. By Proposition~\ref{prop:perfect}, every
$P\in\percat\Lambda$ with $P\Lotimes_\Lambda J=0$ also satisfies
$P\Lotimes_\Lambda M_3(\Delta)=0$. However, $g$ cannot factor through
$f$, since $f(x_0)=0$ and $g(x_0)=zE_{01}\ne0$. In particular, $f$ is
not a universal localization at a set of maps between finitely generated
projective modules, since inverting such a map is equivalent to making
its cone acyclic.

\end{document}